\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Sharp joint-regulator growth of negative null energy at fixed mean energy},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Sharp joint-regulator growth of negative null energy at fixed mean energy}
\ifdefined\AnonymousReview
  \author{Anonymous}
  \hypersetup{pdfauthor={}}
\else
  \author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
    \small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\enspace
    \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
  \hypersetup{pdfauthor={Lin Tao}}
\fi
\date{Revised public manuscript, Revision 3}

\allowdisplaybreaks[2]
\microtypesetup{expansion=false}

\begin{document}
\maketitle
\begin{abstract}
For the massive free scalar field in four-dimensional Minkowski spacetime we minimize a transversely averaged null energy at fixed mean laboratory Hamiltonian on finite smooth Fock superpositions. With transverse momentum cap \(\Lambda\), the sharp negative divergence is proportional to \(\sqrt{\log(\Lambda/m)}\). If the missing null coordinate is instead averaged with a smooth normalized window of width \(\epsilon\), the logarithm is replaced by \(\tfrac12\log(1/(m\epsilon))\) without a hard cap. With both regulators the minimum of these logarithms applies uniformly along all joint vanishing-regulator paths. We determine the same explicit coefficient and matching error for all three cases using an energy-weighted pair kernel, a uniform bound on the stimulated term, and actual fixed-mean-energy vacuum--pair trial states.

For a thin second-null window competing with the same hard transverse cap, we obtain an explicit finite positive subtraction in the energy-weighted vacuum contraction. The subtraction resolves a strictly positive inverse-square-root-logarithmic rise of the optimized negative expectation throughout a fixed compact crossover interval.
The uncapped contraction also has a finite part and a strictly positive linear width correction, with the mass scale kept fixed.
\end{abstract}
\section{Statement and conventions}\label{statement-and-conventions}

Use natural units, \(x^\pm=(t\pm z)/\sqrt2\), \(u=x^+\) and
\(y=x_\perp\). Put \[
Q=\int du\,d^2y\, f(u)h(y):(\partial_+\phi)^2:(u,0,y).
\] Both tests are real, nonnegative, smooth, compactly supported and
nonzero. No normalization is imposed. Interpret this as a form on the
stated packets by integrating their smooth normal-ordered expectations.
No operator restriction theorem on the null plane is assumed. Write \[
F(s)=\int f(u)e^{-isu}du,\qquad G(P)=\int h(y)e^{iP\cdot y}d^2y .
\] Let \(q_\Lambda^{\rm fin}(E)\) be the infimum over normalized finite
sums of smooth compact-momentum Fock sectors, with no common bound on
their particle numbers, each particle having transverse momentum of
length at most \(\Lambda\) and the vacuum-subtracted laboratory
Hamiltonian expectation at most \(E\). For fixed \(m,E>0\), set
\(L=\log(\Lambda/m)\). Then as \(\Lambda\to\infty\), \[
\boxed{q_\Lambda^{\rm fin}(E)=-2\sqrt{E C L}+O(L^{-1/2})},\qquad
C=\frac{2\sqrt2\,\pi}{30(2\pi)^6}
\left(\int_0^\infty s^4|F(s)|^2ds\right)
\left(\int_{\mathbb R^2}|G(P)|^2d^2P\right).
\] Equivalently \(C=\sqrt2\,\|f''\|_2^2\|h\|_2^2/(240\pi^2)>0\).
Constants may depend on the fixed inputs. Every finite cutoff gives a
finite lower bound.

\section{Light-front variables and the pair
kernel}\label{light-front-variables-and-the-pair-kernel}

Use \(a=(k,p)\) with \(p\in\mathbb R^2\), \(k=(\omega-p_z)/\sqrt2>0\),
measure \(da=dk\,d^2p\), and \(b=(l,q)\). Then \[
\omega_a=\frac{1}{\sqrt2}\left(k+\frac{m^2+|p|^2}{2k}\right),\qquad W=\omega_a+\omega_b .
\] Indeed \(p_z=((m^2+|p|^2)/(2k)-k)/\sqrt2\) and
\(|dp_z/dk|=\omega_a/k\). Absorbing the square root Jacobian into
delta-normalized annihilators \(A(a)\), the annihilation part of the
derivative is \[
D(u,y)=-i\int da\,d_a e^{-iku+ip\cdot y}A(a),\qquad
d_a=\frac{\sqrt k}{\sqrt{2(2\pi)^3}}.
\] The coordinate change preserves smooth compact packets supported away
from \(k=0\) in both directions. For the trial states used to attain the
leading coefficient, write \[
c|0\rangle+2^{-1/2}\int da\,db\,\psi(a,b) A^\dagger(a)A^\dagger(b)|0\rangle ,
\quad c=\sqrt{1-\|\psi\|^2},\quad \psi(a,b)=\psi(b,a).
\] A global phase allows \(c\ge0\). Its actual cost is
\(\int W|\psi|^2\). From \(D^2+ D^{\dagger 2}+2D^\dagger D\) one gets \[
\langle Q\rangle=-2c\,\mathrm{Re}\int K\psi\,da\,db+N,\qquad
K=\sqrt2\, d_a d_b F(k+l)G(p+q),
\] \[
N=4\int db\,du\,d^2y\, f(u)h(y)
\left|\int da\, d_a e^{-iku+ip\cdot y}\psi(a,b)\right|^2 .
\] Here the factor \(\sqrt2\) comes from annihilating the pair. The
factor four includes the two choices for the surviving leg. Plancherel
on \((u,y)\) with zero extension to negative \(k\), followed by
symmetry, gives \[
0\le N\le 2\|fh\|_\infty\int k|\psi|^2
=\|fh\|_\infty\int (k+l)|\psi|^2 .
\] All unlabeled pair integrals use \(da\,db\). Define
\(\mathcal D_\Lambda\) by both transverse cuts and \[
I_\Lambda=\int_{\mathcal D_\Lambda}|K|^2/W .
\] Weighted Cauchy--Schwarz gives this lower bound in the
vacuum-plus-two-particle sector. The next section gives a lower bound
with the same leading coefficient for the complete stated class.

\section{A bound uniform in particle
number}\label{a-bound-uniform-in-particle-number}

Let \(B(a,b)=K(a,b)/\sqrt{2}\). Use delta-normalized annihilators
\(A(a)\) and inner products linear in the second slot. Put \[
e=\int_\Omega \omega_a\|A(a)\Psi\|^2da
=\langle H_{\rm lab}\rangle_\Psi\le E,\qquad
Z=\int_{\Omega^2}B(a,b)\langle\Psi,A(b)A(a)\Psi\rangle\,da\,db .
\] With \(D=-i\int_\Omega d_a e^{-iku+ip\cdot y}A(a)\,da\), Wick
ordering gives \[
\langle Q\rangle_\Psi=2\int f(u)h(y)\|D(u,y)\Psi\|^2du\,d^2y-2\operatorname{Re}Z
\ge -2|Z|.
\] Here \(\Omega=(0,\infty)\times\{|p|\leq\Lambda\}\). The support
constraint permits these restrictions because every annihilator acting
on the vector outside the cap gives zero. The restriction precedes use
of the commutator.

Bosonic symmetry and exchange of integration variables allow insertion
of \(2\omega_a/W\) in \(Z\) since its symmetrization is one. Define \[
R(a,b)=\frac{2\sqrt{\omega_a}}{W}B(a,b),\qquad
Y_a=\int_\Omega R(a,b) A(b)\,db,\qquad
X_a=\sqrt{\omega_a}A(a)\Psi .
\] Then \(Z=\int\langle Y_a^\dagger\Psi,X_a\rangle da\). Cauchy--Schwarz
followed by the canonical commutation relations gives \[
|Z|^2\le e\int\|Y_a^\dagger\Psi\|^2da
=e\left(\int_{\Omega^2}|R(a,b)|^2da\,db+S\right),
\qquad S=\int_\Omega\|Y_a\Psi\|^2da .
\] The scalar contraction uses \(\|\Psi\|=1\). In particular \[
\int |R|^2=\int\frac{4\omega_a}{W^2}|B|^2
=\int\frac{2}{W}|B|^2=I_\Lambda .
\] This second exchange is essential for the coefficient. At finite
cutoff the contraction is finite by the integral estimate below, so the
rows are square integrable almost everywhere. The identities can also be
taken first on a common bounded longitudinal interval away from zero
containing the packet supports and then exhausted to \((0,\infty)\),
with the scalar contraction increasing to the displayed value.

\subsection{Uniform stimulated term}\label{uniform-stimulated-term}

Write \(Y_a\Psi=\int T(a,b)X_b\,db\). The pointwise estimate \[
|T(a,b)|=\frac{2\sqrt{\omega_a}}{W\sqrt{\omega_b}}|B(a,b)|
\le\frac{2|B(a,b)|}{\sqrt{\omega_a\omega_b}}
\le \frac{\sqrt2}{(2\pi)^3}|F(k+l)|\,|G(p+q)|
\] uses \(\omega_a/W\le1\) and \(\omega_a\ge k/\sqrt2\) on each leg.
Thus no inverse longitudinal endpoint singularity remains. Define \[
D_*=\frac{\sqrt2}{(2\pi)^3}
\int_0^\infty |F(s)|ds\int_{\mathbb R^2}|G(P)|d^2P<\infty .
\] For each fixed \(a\), integrating the majorant in \(b\) uses
\(s\in(k,\infty)\) and a translated disk in \(P\), hence costs at most
\(D_*\). The column bound is identical with \(s\in(l,\infty)\). Both
hold even after removing the transverse cap from the majorant. The
vector-valued Schur estimate follows directly, \[
S\le\int da\,\left(\int |T(a,b)|db\right)
                 \left(\int |T(a,b)|\|X_b\|^2db\right)
\le D_*^2 e .
\] This controls arbitrary coherence and occupation. Using the squared
integral of the bare Fourier majorant over both transverse labels would
lose uniformity along \(p\simeq-q\). Row and column integration avoid
that loss. No particle-number bound, second energy moment, longitudinal
window or hard total spectral cutoff enters.

\subsection{Finite-cutoff lower bound}\label{finite-cutoff-lower-bound}

For every admissible vector, \[
\boxed{\langle Q\rangle_\Psi\ge -2\sqrt{e(I_\Lambda+D_*^2e)}
\ge -2\sqrt{E(I_\Lambda+D_*^2E)}} .
\] Relative to \(-2\sqrt{E I_\Lambda}\) the extra allowance in magnitude
is at most \(D_*^2 E^{3/2}/\sqrt{I_\Lambda}\) for \(I_\Lambda>0\), by
rationalization. The bounded error in \(I_\Lambda\) likewise costs only
\(O(L^{-1/2})\) at fixed \(E\). The next sections establish this
integral expansion and matching upper bound. No equality of subleading
coefficients is asserted.

\section{The logarithmic coefficient}\label{the-logarithmic-coefficient}

Set \(s=k+l\), \(x=k/s\), \(P=p+q\), \(r=p-xP\). The measure becomes
\(s\,ds\,dx\,d^2P\,d^2r\), with \(0<x<1\). Direct completion of the
square gives \[
W=\frac{|r|^2+B^2}{2\sqrt2\,s x(1-x)},\qquad
B^2=m^2+x(1-x)(2s^2+|P|^2).
\] In particular both positive longitudinal momenta enter the sum \(s\).
Transverse components can cancel. The allowed \(r\) region is \[
R=\{|r+xP|\le\Lambda,\ |(1-x)P-r|\le\Lambda\}.
\] Since \(r=(1-x)p-xq\), it lies in the radius \(\Lambda\) disk. For
\(|P|\le\Lambda/2\) it contains the radius \(\Lambda/2\) disk.
Consequently \[
I_\Lambda=\frac{\sqrt2}{(2\pi)^6}
\int ds\,dx\,d^2P\,s^4 x^2(1-x)^2 |F(s)G(P)|^2\,J,\quad
J=\int_R\frac{d^2r}{|r|^2+B^2}.
\] For \(\Lambda\ge m\),
\(J\le\pi\log(1+\Lambda^2/m^2)\le 2\pi L+\pi\log2\). On
\(|P|\le\Lambda/2\), \[
J\ge\pi\log(1+\Lambda^2/(4B^2))\ge 2\pi L-2\pi\log(2B/m).
\] The logarithmic loss is integrable against the displayed weight by
rapid decay. The discarded \(P\) tail times \(L\) is bounded by the same
decay. Thus \(I_\Lambda=CL+O(1)\) using \(\int_0^1 x^2(1-x)^2 dx=1/30\).
This also controls the two soft longitudinal endpoints and arbitrarily
large \(s\). The norm expression for \(C\) follows by Parseval and
reality of \(f\).

A second integral needed for the trial is uniformly bounded even with
both transverse cuts removed, \[
M=\int (1+s/m)|K|^2/W^2 <\infty .
\] Indeed replace \(J\) in the preceding formula by
\((1+s/m)2\sqrt2\,s x(1-x)\pi/B^2\), using the whole-plane integral of
\((|r|^2+B^2)^{-2}\). Now \(B\ge m\) suffices.

\section{Matching trial states}\label{matching-trial-states}

For clarity an explicit smooth exhaustion is given here. Let
\(\theta(t)=e^{-1/t}\) for \(t>0\) and zero otherwise,
\(U(t)=\theta(t)/(\theta(t)+\theta(1-t))\). For integers \(n\ge 3\) put
\[
v_n(k,p)=U(nk/m-1)\,U(2-k/(nm))\,U(n(1-|p|^2/\Lambda^2)-1),
\qquad \chi_n=v_n(a)v_n(b).
\] These symmetric pair cutoffs approach one almost everywhere inside
both caps. At each fixed sufficiently large \(\Lambda\), choose the
first \(n\) for which \[
A_n=\int\chi_n^2 |K|^2/W\ge I_\Lambda-C .
\] It exists by dominated convergence and \(C>0\). This choice precedes
passage to the large-cutoff limit. Take \[
\psi=\sqrt{E/A_n}\,\chi_n\,\overline K/W .
\] It is a smooth compact packet also in laboratory momenta. Its mean
energy is exactly \(E\), its squared norm is at most
\(EM/A_n=O(L^{-1})\), and the vacuum amplitude is real for all
sufficiently large cuts. Moreover \[
N\le \|fh\|_\infty\,m EM/A_n=O(L^{-1}).
\] Since \(\chi_n\ge\chi_n^2\), the interference integral is real and at
least \(\sqrt{E A_n}\). Hence \[
-2\sqrt{E I_\Lambda}\le q_\Lambda^{0+2}(E)
\le -2\sqrt{1-EM/A_n}\sqrt{E A_n}
+\|fh\|_\infty m EM/A_n .
\] The trial-state upper bound holds also for the larger finite-sector
class. Together with the uniform lower bound it proves the stated
expansion. No minimizer or simultaneous uniform compact support was
assumed. The pair probability vanishes while its conditional mean energy
diverges. A transverse cutoff does not impose a laboratory spectral cap.

\section{A smooth second-null window and the joint limit}\label{regulators}

Let \(g\) be fixed, real and nonnegative in \(C_c^\infty(\mathbb R)\), with integral one. Write \(v=x^-\) and \(g_\epsilon(v)=\epsilon^{-1}g(v/\epsilon)\). Replace evaluation at \(v=0\) by averaging against \(g_\epsilon\), with all other inputs unchanged. Allow \(\Lambda=\infty\), meaning there is no individual cap. Then uniformly as
\[
 L_g=\min\left\{\log(\Lambda/m),\tfrac12\log\bigl(1/(m\epsilon)\bigr)\right\}\longrightarrow\infty,
 \qquad
 q_{\Lambda,\epsilon}^{\rm fin}(E)=-2\sqrt{EC L_g}+O(L_g^{-1/2}).
\]
This statement is about the leading logarithm. It does not assert an order-one crossover function at comparable scales.

Use the variables of Section~\ref{the-logarithmic-coefficient}, setting \(d=2s x(1-x)\) and \(A^2=m^2+x(1-x)|P|^2\), so \(B^2=A^2+ds\). The sum of the two positive momenta conjugate to \(v\) is \(b=(|r|^2+A^2)/d\). The pair kernel is multiplied by \(\widehat g(\epsilon b)\); the laboratory pair energy remains \((s+b)/\sqrt2\). In the radial integral \(J\), replacing \(|\widehat g(\epsilon b)|^2\) by \(\mathbf 1_{b\le 1/\epsilon}\) has uniform absolute cost at most
\[
 \pi\int_0^\infty
 \left||\widehat g(t)|^2-\mathbf 1_{t\le1}\right|\,\frac{dt}{t}.
\]
To see this, extend the error integral to the full \(r\) plane, substitute \(b\), and use \((s+b)^{-1}\le b^{-1}\). The integral is finite because \(\widehat g(0)=1\), \(\widehat g\) is smooth, and it decreases rapidly at infinity.

After this replacement, use the original disk comparison: the cap intersection always lies in the disk of radius \(\Lambda\), and contains the disk of radius \(\Lambda/2\) when \(|P|\le\Lambda/2\). The exact step integral on either disk of radius \(R_0\), divided by \(\pi\), is
\[
 \left[\min\left\{\log(1+R_0^2/B^2),\,
      \log\left(\frac{s+1/\epsilon}{s+A^2/d}\right)\right\}\right]_+ .
\]
For \(R_0\in\{\Lambda,\Lambda/2\}\) and \(\Lambda\ge m\), the first entry differs from \(2\log(\Lambda/m)\) by at most a constant plus \(\log(B^2/m^2)\). For \(m\epsilon\le1\), the second differs from \(\log(1/(m\epsilon))\) by at most \(\log(1+s/m)+|\log((s+A^2/d)/m)|\). Both errors are integrable against the original external weight \(s^4 x^2(1-x)^2 |F(s)G(P)|^2\): the only endpoint growth is logarithmic, \(s+A^2/d\) has a positive lower bound, and the Fourier factors decrease rapidly. Taking a minimum and then a positive part does not increase the maximum error. The missing lower-bound mass at \(|P|>\Lambda/2\) times \(L_g\) remains bounded, since \(L_g\le\log(\Lambda/m)\). For \(\Lambda=\infty\) omit the first entry and the tail. Hence the new vacuum contraction is \(I_{\Lambda,\epsilon}=C L_g+O(1)\) with the original coefficient \(C\).

The two exchanges and canonical contraction in Section~\ref{uniform-stimulated-term} apply with the symmetric multiplier. The absolute bound \(|\widehat g|\le1\) keeps the stimulated estimate uniform on the full momentum domain. For the upper trial, use the modified kernel and smooth compact exhaustion at fixed regulator values; if the hard cap is absent, exhaust the entire transverse plane. The integral controlling norm and the positive Wick term is bounded by the original uncapped weighted integral \(M\). For the number term, first use Plancherel at fixed \(v\): the additional input phase has modulus one. Then positively average against \(g_\epsilon\), retaining the same number-term bound. The actual mean energy is \(E\) by the same normalization. Combining the two sides yields the stated error without introducing a second energy moment.

\section{Literature and scope}\label{literature-and-scope}

\begin{itemize}
\item
  A single annulus \(c_0\Lambda<|r|<\Lambda\) with fixed \(0<c_0<1\)
  contributes at most \(2\pi\log(1/c_0)\) to \(J\). Such a trial alone
  cannot realize this divergence with the given mean budget. The
  coherent sum across scales is essential to this construction.
\item
  As a normalization check, \(C\) uses
  \(\int_0^\infty s^4|F|^2=\pi\|f''\|_2^2\) and
  \(\int|G|^2=(2\pi)^2\|h\|_2^2\). The derivation is analytic.
  Reproduction requires only the two Jacobians, the disk integrals and
  the displayed smooth exhaustion. No numerical inputs or external
  certificates enter.
\item
  \href{https://arxiv.org/pdf/2108.06068}{Fliss and Freivogel,
  arXiv:2108.06068, §2.1}, especially (2.28)--(2.34) and (2.39)--(2.42),
  identify opposite transverse momenta and exhibit shell enhancement
  using squeezing. That mechanism is prior work. Their shell scaling
  does not supply this fixed laboratory first-moment optimization. Here
  the sum momentum has an ordinary smooth Fourier weight and a two-sector
  trial already realizes the matching upper estimate.
\item
  \href{https://arxiv.org/pdf/gr-qc/0209036}{Fewster and Roman,
  arXiv:gr-qc/0209036, §II}, especially (II.6)--(II.9), use vacuum--pair
  interference and a momentum cone for a massless null worldline. The
  transverse Fourier factor and the massive two-leg energy cost in this
  optimization require separate estimates. No inference about their mean
  energy is needed.
\item
  The comparison is targeted. Priority remains unverified. The lower
  estimate is uniform in particle number on the finite-sector smooth
  domain specified above. We do not identify an infinite-sector closed
  form or treat interacting fields or gravity. The genuine smooth-window
  estimate is for the same free field and fixed laboratory first moment.
\item
  \href{https://arxiv.org/abs/2510.26247}{Fliss and Rolph,
  arXiv:2510.26247} derive quantum-null-energy inequalities using
  entropy and modular Hamiltonians. Their state-independent semi-local
  bounds address different observables and do not compute an infimum
  under a fixed laboratory first moment and the present per-particle
  transverse momentum cap.
\item
  \href{https://arxiv.org/abs/2111.05772}{Fliss, Freivogel and Kontou,
  arXiv:2111.05772} derive finite double-null bounds without imposing our
  fixed laboratory mean-energy budget. Two-null smoothing as a regulator is
  not new; the distinct statement here is its sharp fixed-mean-energy law
  with transverse averaging, including the joint asymptotic.
\end{itemize}

The transverse momentum cap used in this work is not a hard cutoff on
the laboratory Hamiltonian spectrum; the longitudinal light-front
momenta are unrestricted. The formal uncut instability is witnessed by
smooth packets of finite energy expectation, not by an assertion about
the spectrum of a null-restricted operator.

\section{Finite mean-energy comparison of the two regulators}

\subsection{Finite subtraction and the optimized rise}
The following subtraction has a definite sign, explicit normalization and a uniform
error. Its transfer to the all-finite-sector infimum holds at the
stated precision. The two contraction expansions have an explicit common
finite part. At the variational step each error is individually smaller
than the effect to be resolved.

\subsubsection{Fixed data and
normalization}\label{Fine-fixed-data-and-normalization}

Use \(u=x^+=(t+z)/\sqrt2,\ v=x^-=(t-z)/\sqrt2,\ y=x_\perp\). For the
massive real free scalar of mass \(m>0\), average
\(:(\partial_u\phi)^2:\) against \(f(u)h(y)g_\ell(v)\,du\,d^2y\,dv\).
The two fixed nonzero, nonnegative tests \(f,h\) are smooth and
compactly supported. The even nonnegative unit-mass smooth compact bump
gives \(g_\ell(v)=g(v/\ell)/\ell\) or \(g_0=\delta_0\). Denote the
expectation by \(Q_\ell(\Psi)\) and the infimum by
\(q_{\Lambda,\ell}(E)\). The vectors are normalized finite sums of
smooth compact-momentum Fock sectors, with no common particle ceiling,
\(|p_\perp|\le\Lambda\) on every leg and vacuum-subtracted laboratory
mean energy at most \(E>0\). We also prove the result with energy
exactly \(E\).

Use Fourier transforms \(F,G,j\) of \(f,h,g\) with phases
\(-isu,+iP\cdot y,-itv\), respectively, and no prefactors. Set
\(D(t)=1-|j(t)|^2\), \(L=\log(\Lambda/m)\). All estimates are uniform
for \(\ell=\xi/(\Lambda^2 L_+)\), \(1/2\le\xi\le2\), at fixed \(L_+>0\),
and include zero width when specified.

For \(a=(k,p)\), \(p\in\mathbb R^2\), put \[
 k=(\omega_a-p_z)/\sqrt2>0,\quad
 \nu_a=(m^2+|p|^2)/(2k),\qquad
 \omega_a=(k+\nu_a)/\sqrt2 .
\] Since \(p_z=(\nu_a-k)/\sqrt2\), the absolute Jacobian is
\(\omega_a/k\). Hence the invariant measure is \(da/[2k(2\pi)^3]\) for
\(da=dk\,d^2p\). With delta-normalized annihilators \(A(a)\), the
derivative annihilation coefficient is \(-ic_a\) times the plane wave
with phase \(-iku-i\nu_av+ip\cdot y\), where \(c_a^2=k/[2(2\pi)^3]\).
For \(b=(l,q)\), define \[
 B=B_\ell(a,b)=c_ac_bF(k+l)G(p+q)j(\ell(\nu_a+\nu_b)),\quad
 W=\omega_a+\omega_b,\qquad I=I_{\Lambda,\ell}=\int_{\Omega^2}2|B|^2/W\,da\,db ,
\] with \(\Omega=(0,\infty)\times\{|p|\le\Lambda\}\). The factor two
squares the vacuum-to-normalized-pair factor \(\sqrt2\). The two
derivatives give the minus sign in the anomalous expectation.

\subsubsection{The common finite part and the true
window}\label{Fine-the-common-finite-part-and-the-true-window}

Set \(s=k+l,\ x=k/s,\ P=p+q,\ r=p-xP,\ d=2sx(1-x)\). The Jacobian is
\(s\). Expanding both transverse squares cancels the cross term and
gives \[
 A_0^2=m^2+x(1-x)|P|^2,\quad M^2=A_0^2+ds,\quad
 b_-=\nu_a+\nu_b=(|r|^2+A_0^2)/d,\quad W=(s+b_-)/\sqrt2 .
\] Thus, with \(s>0,\ 0<x<1,\ P\in\mathbb R^2\), \[
 d\mu=\frac{\sqrt2}{(2\pi)^6}s^4x^2(1-x)^2|F(s)G(P)|^2\,ds\,dx\,d^2P,\qquad
 I=\int d\mu\int_{\mathcal R}\frac{|j(\ell b_-)|^2}{|r|^2+M^2}\,d^2r ,
\] where \(\mathcal R=\{|r+xP|\le\Lambda,\ |(1-x)P-r|\le\Lambda\}\).

\textbf{Boundary test.} The vector \(r=(1-x)p-xq\) lies in the
radius-\(\Lambda\) disk. For \(|P|\le\Lambda/2\) the disk of radius
\(\Lambda-|P|\) lies inside the intersection. Filling the missing
annulus costs at most
\(2\pi\log(\Lambda/(\Lambda-|P|))\le4\pi|P|/\Lambda\). For the
complementary tail even the full disk costs at most
\(\pi\log(1+\Lambda^2/m^2)\), integrable there against a rapidly
decreasing tail with total cost \(O(\Lambda^{-1})\). These bounds apply
separately to \(1,|j|^2,D\). Thus the disk replacement has vanishing
error even for the absolute contractions.

At zero width the disk integral equals \[
 2\pi L-\pi\log(M^2/m^2)+\pi\log(1+M^2/\Lambda^2).
\] The last term integrates to \(O(\Lambda^{-2})\). Define \[
 C=2\pi\int d\mu>0,\qquad B_*=-\pi\int\log(M^2/m^2)\,d\mu .
\] Both are finite. The sharing integral in \(C\) is \(1/30\), agreeing
with the manuscript.

\textbf{Longitudinal endpoint test.} For the disk subtraction
\(I_{\Lambda,0}-I_{\Lambda,\ell}\), integrate in \(t=\ell b_-\). The
exact radial factor is \[
 \pi\int_\alpha^{\alpha+c}\frac{D(t)}{t+\beta}\,dt,\qquad
 \alpha=\ell A_0^2/d,\quad c=\xi/(L_+d),\quad \beta=\ell s .
\] This formula retains the entire mass shell. Since
\(0\le D(t)\le K\min(t^2,1)\), both \(\sup_{t>0}D(t)/t\) and
\(\int_0^\infty D(t)t^{-2}dt\) are finite. Dropping \(\beta\) costs at
most \(K\beta\). Translating the integration interval to \([0,c]\) then
costs at most \(K\alpha\) by the bounded integrand, even when the
intervals are disjoint. The total integrated error is \[
 O\left(\ell\int(s+A_0^2/d)\,d\mu\right)=O(\Lambda^{-2}).
\] Indeed division by \(d\) leaves \(s^3x(1-x)/2\) in the polynomial
weight. This handles simultaneous \(s\downarrow0\) and \(x\to0,1\),
without any uniform smallness assumption on \(\alpha\). The limiting
integral is finite by the same \(1/d\) bound.

Consequently the expansions are \[
 \boxed{\begin{aligned}
 I_{\Lambda,0}&=CL+B_*+O(\Lambda^{-1}),\\
 I_{\Lambda,\ell}&=CL+B_*-\mathcal A(\xi)+O(\Lambda^{-1}),\\
 \mathcal A(\xi)&=\pi\int d\mu\int_0^{\xi/(L_+d)}
                   (1-|j(t)|^2)\,\frac{dt}{t}.
 \end{aligned}}
\] The common term is computed before taking any square root. The
density \(g\) is positive on an interval, so a nonzero frequency cannot
have constant phase almost everywhere on its support. Hence \(D(t)>0\)
for \(t>0\) and \(\mathcal A(\xi)\ge\mathcal A(1/2)>0\). A sharp step in
frequency would generally change this finite term.

\subsubsection{A uniform lower bound sensitive to near
minimizers}\label{Fine-a-uniform-lower-bound-sensitive-to-near-minimizers}

All operators below act on the capped space before applying the
commutation relations. Use the integrated vector norm in \(a\) and inner
products linear in the second argument. Write \[
 U=2\overline B/W,\quad R(a,b)=\sqrt{\omega_a}\,\overline{U(a,b)},\quad
 X_a=\sqrt{\omega_a}A(a)\Psi,\quad
 V_a=\int\overline{R(a,b)}A^\dagger(b)\Psi\,db .
\] Let \(e=\|X\|^2,\ n=\int\|A(a)\Psi\|^2da\) and
\(S=\int\|\int R(a,b)A(b)\Psi\,db\|^2da\). Symmetry averages
\(2\omega_a/W\) to one in the anomalous pairing. In the scalar
contraction it gives \(\int|R|^2=I\). Thus for normalized \(\Psi\) \[
 Q_\ell=N-2\operatorname{Re}\langle V,X\rangle,\quad
 \|V\|^2=I+S,\quad
 0\le N\le\|fh\|_\infty\int k\|A(a)\Psi\|^2da .
\] For the last inequality the number term is twice the weighted squared
derivative annihilation norm. Apply Plancherel in \(u,y\) at each fixed
\(v\), using \(2(2\pi)^3c_a^2=k\), then average over the probability
window.

Two uniform estimates suffice, \[
 \|R\|_{\rm op}\le K,\qquad \int(1+k)|U|^2\,da\,db\le K .
\] For the first, \(\sqrt{\omega_a}/W\le(2m)^{-1/2}\) and
\(\sqrt{kl}\le(k+l)/2\) give uniform row and column integrals by
\(\int s|F(s)|ds\,\|G\|_1\). For the second,
\(|U|^2\le |B|^2/(\omega_a\omega_b)\). The resulting majorant is a
constant times \[
 \frac{k^2l^2|F(k+l)G(p+q)|^2}{(m^2+|p|^2)(m^2+|q|^2)} .
\] At fixed \(P\), Cauchy--Schwarz in \(p\) bounds the transverse
convolution of the reciprocal denominators by \(\pi/m^2\). The extra
\(k\) is integrable. These proofs use \(|j|\le1\), including the
unsmeared case.

For a row creation field with kernel \(J\), its squared integrated norm
on \(\Psi\) is at most \(\|J\|_{\rm HS}^2(1+n)\) by commuting once and
applying Cauchy--Schwarz. Let \(t_0=\sqrt{E/I}\) and
\(\rho=\|X-t_0 V\|^2\). Dividing the residual by \(\sqrt{\omega_a}\)
yields \[
 n\le 2\rho/m+2t_0^2\|U\|_{\rm HS}^2(1+n),\qquad
 S\le\|R\|_{\rm op}^2 n\le K_E(\rho+t_0^2),
\] where \(n\le E/m\). This argument avoids relying on any cancellation
in an operator product. It also distinguishes the growing
Hilbert--Schmidt norm of \(R\) from its bounded operator norm.

Expansion of the square gives exactly \[
 Q_\ell+2\sqrt{EI}=N+(E-e)/t_0+\rho/t_0-t_0S .
\] For large \(I\) this implies \[
 Q_\ell+2\sqrt{EI}\ \ge\
 N+(E-e)/t_0+\rho/(2t_0)-K_E t_0^3 . \tag{Fine.1}
\] In particular the lower error is \(O_E(I^{-3/2})\) with no particle
ceiling. Using only \(S=O_E(1)\) here would lose the requested
coefficient.

\subsubsection{Directly calibrated smooth trials for both
widths}\label{Fine-directly-calibrated-smooth-trials-for-both-widths}

For each large cap choose one real smooth \(0\le\chi\le1\) compactly
supported in the interior of \(\Omega\) with \[
 \|\sqrt{\omega_a}(1-\chi(a)\chi(b))U_0\|_{\rm HS}\le L^{-1},
\] where \(U_0\) uses zero width. Such cutoffs exist by exhaustion at
fixed cap since the squared norm without the cutoff factor is
\(I_{\Lambda,0}<\infty\). The same estimate holds simultaneously for
every width by \(|U_\ell|\le|U_0|\). Write \(U_c=\chi(a)\chi(b)U_\ell\),
and define \(V_c\) by substituting \(U_c\) for \(U\). The cutoffs can
approach both the cap and the longitudinal endpoints as \(\Lambda\)
grows.

Set \[
 P^\dagger=\tfrac12\int U_c(a,b)A^\dagger(a)A^\dagger(b)\,da\,db,\quad
 \Psi(t)=\frac{(1+tP^\dagger+t^2(P^\dagger)^2/2)|0\rangle}
 {\|(1+tP^\dagger+t^2(P^\dagger)^2/2)|0\rangle\|}.
\] These are actual smooth compact laboratory packets by the mass-shell
change of coordinates. The sector-\(j\) to sector-\(j+2\) creator norm
is at most \(\sqrt{(j+1)(j+2)}\|U_c\|_{\rm HS}/2\) by symmetrization.
Hence \(n(t)=O(t^2)\) and \(\|\Psi_4(t)\|=O(t^2)\) for
\(0\le t\le2t_0\), uniformly.

The annihilator commutator cancels the \(1/2\) in the pair creator, and
its two placements in the square cancel the Taylor factor \(1/2\).
Consequently \(X=tV_c[\Psi_0+\Psi_2]\), where brackets specify the input
vector. Compared with the full physical \(V[\Psi]\), the discrepancy
obeys \[
 \|X-tV[\Psi]\|
 \le t\sqrt5 L^{-1}+t\sqrt{5I}\,\|\Psi_4\|
 =O_E(I^{-1}) . \tag{Fine.2}
\] The first term uses the common cutoff bound on sectors zero and two,
and the second uses the full creation field on sector four. The estimate
is uniform since \(I\asymp L\). Omitting sector four would leave the
creation field on sector two with an error estimate of order
\(I^{-1/2}\) in norm, too large for this argument.

For these vectors \(S=O(t^2)\) by the operator bound on \(R\). The
reverse triangle inequality in (Fine.2) therefore gives \[
 |\sqrt{e(t)}-t\sqrt I|
 \le O_E(I^{-1})+tS/(\sqrt{I+S}+\sqrt I)=O_E(I^{-1}).
\] Energy is continuous, vanishes at zero and exceeds \(E\) at \(2t_0\)
for large caps. For each width choose a root \(e(t)=E\). Every such root
on this interval satisfies \(|t-t_0|=O_E(I^{-3/2})\). Thus (Fine.2)
still gives \(\|X-t_0V\|=O_E(I^{-1})\) at the calibrated root. The
scalar \(t\) and kernel adapt to the width while the laboratory budget
and admissible domain remain identical.

Finally the same commutator without \(\sqrt{\omega_a}\) gives \[
 N\le 3\|fh\|_\infty t^2\|\sqrt{k}\,U_c\|_{\rm HS}^2=O_E(I^{-1}).
\] Apply the exact square identity at \(t_0\), with \(e=E\) and
\(\rho=O_E(I^{-2})\). The upper error is \(O_E(I^{-1})\). No passage to
a nonsmooth optimizer or infinite-sector trial is required.

\subsubsection{Transfer and scope of the
decision}\label{Fine-transfer-and-scope-of-the-decision}

For each width, including zero, (Fine.1) and the trials give \[
 -K_E I^{-3/2}\le q_{\Lambda,\ell}(E)+2\sqrt{EI}\le K_E I^{-1}.
\] The same bounds hold for the equality-constrained infimum. Moreover,
any admissible sequence within \(O_E(I^{-1})\) of its infimum has
\(N=O_E(I^{-1})\), \(E-e=O_E(I^{-3/2})\), \(\rho=O_E(I^{-3/2})\), and
\(n,S=O_E(I^{-1})\) by (Fine.1). Thus hidden occupation in higher
sectors cannot modify the tested coefficient. These assertions concern
sufficiently accurate sequences and assume no attainment.

Subtract the two infima using the exact contractions. The leading
difference is
\(2\sqrt E(I_{\Lambda,0}-I_{\Lambda,\ell})/(\sqrt{I_{\Lambda,0}}+\sqrt{I_{\Lambda,\ell}})\).
Substitution gives \[
 \boxed{\begin{aligned}
 I_{\Lambda,\ell}-I_{\Lambda,0}&=-\mathcal A(\xi)+O(\Lambda^{-1}),\\
 q_{\Lambda,\ell}(E)-q_{\Lambda,0}(E)
 &=\sqrt{E/C}\,\mathcal A(\xi)L^{-1/2}+O_E(L^{-1}) .
 \end{aligned}}
\] The strictly positive minimum of \(\mathcal A\) makes the rise
uniform for sufficiently large caps. Translation averaging in \(v\)
independently checks the weak sign because those translations preserve
the cap and laboratory energy. The strict coefficient comes from the
subtraction and the finer two-sided variational estimates. The
conclusion is confined to this massive scalar and the stated
finite-sector class.

\section{Finite part and linear correction without a transverse cap}

Keep the same massive scalar and profiles \(f,h,g\) and fix the physical
mass scale \(m>0\). Here \(I_{\infty,\ell}\) denotes only the
energy-weighted vacuum contraction in the preceding sections. Put
\(H(t)=|\widehat g(t)|^2\) and \(D(t)=1-H(t)\), with the Fourier transform
without normalization factors as above. For \(s>0,\ 0<x<1,\ P\in\mathbb R^2\),
set
\[
 d=2sx(1-x),\quad A_0^2=m^2+x(1-x)|P|^2,\quad a=A_0^2/d.\]
\[
 d\mu=\frac{\sqrt2}{(2\pi)^6}s^4x^2(1-x)^2
       |\widehat f(s)\widehat h(P)|^2\,ds\,dx\,d^2P .
\]
Writing the relative transverse momentum as \(r=p-xP\) gives the
combined conjugate frequency \(a+|r|^2/d\). In the uncapped plane its
radial measure is \(\pi d\,db\), where \(b=a+|r|^2/d\). The longitudinal
Jacobian is \(s\), so the exact positive integral becomes
\[
 I_{\infty,\ell}=\pi\int J(\ell a,\ell s)\,d\mu,\qquad
 J(\alpha,\beta)=\int_\alpha^\infty\frac{H(t)}{t+\beta}\,dt,\qquad
 C=2\pi\int d\mu .
\]
The identity is obtained by monotone exhaustion at each fixed
\(\ell>0\). In particular, no small-longitudinal-momentum window is
discarded.

The finite part and coefficient at this fixed scale are
\[
 \begin{split}
 \kappa_g&=-\int_0^\infty H'(t)\log t\,dt,\qquad
 K_g=-\int_0^\infty H'(t)\frac{dt}{t}=\int_0^\infty \frac{D(t)}{t^2}\,dt,\\
 B_\infty&=\pi\int\left[\kappa_g-\log((s+a)/m)\right]d\mu,\qquad
 D_g=\pi K_g\int s\,d\mu>0 .
 \end{split}
\]
Then the exact expansion is
\[
 I_{\infty,\ell}
 =\frac C2\log\frac1{m\ell}+B_\infty+\ell D_g+O((m\ell)^{3/2}).
\]
For the error, \(H\) is Schwartz and even, \(H(0)=1\), and \(H'(t)=O(t)\)
at the origin. Integrating \(J\) by parts and subtracting the logarithm,
finite part and linear term gives
\begin{align*}
 J+\log(\alpha+\beta)-\kappa_g-\beta K_g
 &=\int_0^\alpha H'(t)\left[\log\frac{t}{\alpha+\beta}
                           +\frac{\beta}{t}\right]dt\\
 &\quad+\int_\alpha^\infty H'(t)
     \left[\frac{\beta}{t}-\log(1+\beta/t)\right]dt .
\end{align*}
The first integral is bounded by \(C_g(\alpha^2+\alpha\beta)\), using
\(|H'|\le C_g t\) and \(\log(1+\beta/\alpha)\le\beta/\alpha\).
For the second use \(0\le z-\log(1+z)\le z^{3/2}\) and
\(\int_0^\infty |H'(t)|t^{-3/2}dt<\infty\). Upon substituting
\(\alpha=\ell a,\ \beta=\ell s\) the error is integrable uniformly:
the \(a^2\) term cancels the \(x^2(1-x)^2\) in \(d\mu\), leaving
\(s^2 A_0^4/4\) times the Fourier weights, and the other moments are
controlled by \(2as\le a^2+s^2\) and Schwartz decay. The logarithm is
also integrable, since \((s+a)/m\ge 2/(s/m)+s/m\). No monotonicity of
\(H\) is required. Strict positivity of \(K_g\) follows because a
nonnegative smooth density supported on a set with interior cannot
have constant Fourier phase at any positive frequency.

At fixed \(m,f,h\), \(B_\infty\) need not have a fixed sign. For the
admissible dilation \(g_\lambda(v)=\lambda^{-1}g(v/\lambda)\) with
constant dimensionless \(\lambda>0\), one has
\(\kappa_{g_\lambda}=\kappa_g-\log\lambda\) and
\(K_{g_\lambda}=\lambda K_g\). Thus a unique \(\lambda\) along this
dilation family makes \(B_\infty=0\), and the linear term there is
still positive. This is a statement about the contraction, not about
a linear-width correction to the optimized all-sector energy bound.
In particular the larger variational remainders established above
cannot be discarded in order to infer such a correction.

\section*{Declarations}
Funding: None.

Conflicts of interest: None.

Data availability: All derivations are included in the article. The accompanying algebra checks are optional and do not establish the asymptotic estimates. No datasets were used.

AI assistance: The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work. OpenAI Codex assisted with manuscript revision, literature comparison, proof checking and the supplementary algebra checks in the preceding version.

\end{document}